\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=27mm,right=27mm,top=29mm,bottom=28mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{RGB}{24,57,83}
\definecolor{link}{RGB}{9,84,124}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdfauthor={Zhihan Wang},
  pdftitle={Two transitions for nearest adjacency spectra of balanced complete multipartite graphs},
  pdfkeywords={spectral distance, complete multipartite graph, cospectrality, Lean}]{hyperref}
\allowdisplaybreaks[2]
\makeatletter
\def\ps@note{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\color{ink}\sffamily
     Zhihan Wang\hfil Two transitions for nearest adjacency spectra}\vskip4pt
     {\color{ink!35}\hrule height .4pt}}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\M}{\mathcal M}

\newcommand{\tool}[1]{\texttt{\detokenize{#1}}}
\newcommand{\err}{\mathcal E}
\newcommand{\powlist}[2]{#1^{[#2]}}
\newcommand{\Q}{Q_r}
\newcommand{\qc}{q_{r,n}}
\newcommand{\cF}{\mathcal F}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Two transitions for nearest adjacency spectra\\[4pt]
of balanced complete multipartite graphs\par}
\vspace{10pt}
{\large\href{https://orcid.org/0009-0007-5816-8489}{Zhihan Wang}\par}
\end{center}
\vspace{1pt}

\begin{abstract}
We minimize the sum of the $p$th powers of absolute differences between
ordered adjacency eigenvalues and those of the complete $r$-partite graph
with $n$ vertices per part.
For fixed $0<p<1$ and sufficiently large $r$, the nearest nonisomorphic
graph changes exactly twice as $n$ increases above a constant depending on $p$. It first isolates
a vertex, then moves a vertex between parts, and finally joins a detached
vertex only to its former part. The transition sizes are asymptotic to
$2p^{-1/p}r^{2/p-1}$ and $p^{-1/p}r^{2/p}$. We determine their first
relative corrections using Murakami's structural results and finite
differences. At $p=1$ we obtain the first two neighbours for all $r\ge3$
and all sufficiently large $n$, with a uniform cutoff. We also give a
finite classification within complete multipartite graphs with isolates.
The main theorems are formalized in Lean.
\end{abstract}

\noindent{\small\textbf{Keywords}\quad adjacency spectrum, cospectrality, multipartite graph.\hfill\textbf{MSC 2020}\quad 05C50, 15A18.}

\section{Two changes of the nearest graph}\label{sec:intro}

Write $\lambda_1(G)\ge\cdots\ge\lambda_N(G)$ for the adjacency
eigenvalues of a finite simple graph $G$. For graphs of the same order set
\[
 D_p(G,T)=\sum_{k=1}^N |\lambda_k(G)-\lambda_k(T)|^p,\qquad p>0 .
\]
We count graphs up to isomorphism and exclude the target itself.
Fix $r\ge3$, $n\ge2$ and put $N=rn$, $L=(r-1)n$.
A bracketed superscript denotes repetition. For $T=T_{r,n}=K_{\powlist n r}$
we use three competitors in the notation of Murakami~\cite{M}.
\begin{align*}
 Z&= K_{n-1,\powlist n{r-1}}\sqcup K_1 ,
 &I&= K_{n-1,\powlist n{r-2},n+1} ,\\
 H&= \overline K_{n-1}\vee(K_1\sqcup K_{\powlist n{r-1}}).
\end{align*}
Here $\sqcup$ denotes disjoint union and $\vee$ the join.
In $Z$, joining the isolate to the short part gives $H$.
Putting it into a full part gives $I$.

\begin{theorem}[Two transitions]\label{thm:main}
Fix $0<p<1$. There are an integer $n_0=n_0(p)$ and integer functions
$i=i_p(r)$, $j=j_p(r)$ with
\begin{equation}\label{eq:scales}
 i_p(r)\sim 2p^{-1/p}r^{2/p-1},\qquad
 j_p(r)\sim p^{-1/p}r^{2/p}\qquad (r\to\infty).
\end{equation}
For all sufficiently large $r$ we have $n_0<i$ and $i+1<j$. For such $r$
the table lists all minimizers among simple $G\not\cong T$ of order $rn$ for $n\ge n_0$.
\[
\begin{array}{c@{\quad}ccccc}
\toprule
 n & [n_0,i) & i & (i,j) & j & (j,\infty)\\
\midrule
 \text{minimizer} & Z & I & I & H & H\\
 \text{possible tie with}
 & \text{none} & Z & \text{none} & I & \text{none}\\
\bottomrule
\end{array}
\]
The additional graph minimizes exactly when the two losses agree.
\end{theorem}

To measure the error in the leading terms, put
\[
 b=p^{-1/p},\qquad A=2b r^{2/p-1},\qquad B=b r^{2/p},\qquad
 C=\frac{r^2}{B}=b^{-1}r^{-2(1-p)/p}.
\]

\begin{theorem}[First relative corrections]\label{thm:refined}
For the cuts of Theorem~\ref{thm:main}, as $r\to\infty$,
\begin{equation}\label{eq:refined}
 1-\frac{i_p(r)}{A}\sim\frac{2/r+C}{p},
 \qquad
 1-\frac{j_p(r)}{B}\sim\frac{(2/r)^p+C}{p}.
\end{equation}
\end{theorem}

Both cuts eventually lie below their leading approximations. In the
first formula the two summands have the same order at $p=2/3$, and in
the second at $p=\sqrt3-1$. In each case $C$ dominates above the
indicated exponent. The equivalences give the leading relative error.
When the summands have different orders they do not specify the next
coefficient of the smaller order.

\begin{theorem}[Manhattan distance]\label{thm:manhattan}
For every $r\ge3$ and $n\ge2$,
\[
 D_1(H,T)<D_1(I,T)<D_1(Z,T)<2.
\]
For all sufficiently large $r,n$, these are the first three neighbours,
in this order. Every graph of the same order outside the isomorphism
classes of $T,H,I,Z$ then has $D_p(G,T)\ge2$ for every $0<p\le1$.
\end{theorem}

\begin{theorem}[Uniformity in the exponent]\label{thm:fixed}
Fix $r\ge3$ and $0<p_0\le1$. For all sufficiently large $n$,
simultaneously for $p_0\le p\le1$, the unique first and second
neighbours among all simple graphs are $H$ and $I$, respectively.
At $p=1$ there is an absolute $n_*$ such that this ordering of the
first two holds for every $r\ge3$ and $n\ge n_*$.
\end{theorem}

We do not give explicit lower cutoffs for the unrestricted results.
In particular Theorem~\ref{thm:manhattan} leaves open the classification
at arbitrary finite $r,n$. Theorems~\ref{thm:main} and~\ref{thm:refined} keep $p$ fixed. We assert
no uniformity as $p$ approaches one.

\subsection{Background and proof strategy}

Abdollahi and Zakeri~\cite{AZ} conjectured that $I$ is nearest for
balanced complete tripartite graphs under two spectral distances.
Jovanovi\'c, Sedlar and \v{S}krekovski~\cite{JSS} disproved the
conjectures using the tripartite instance of $H$. They also studied
multipartite competitors with isolates in~\cite[Section~4]{JSS}.
Their work on cocktail party graphs~\cite{CP} treats $n=2$ for the
Manhattan distance. For the tripartite problem see also~\cite{Fang,Daksh}.
Within the multipartite class with isolates, Wang~\cite{W} obtained the
first two neighbours for strictly increasing convex losses when $r=3$
and $n\ge3$. We recover this special case.

Murakami~\cite[Theorems 1.1, 1.3 and 1.5]{M} studied the unrestricted
problem for $p=1,2$. In the joint large-parameter range, the squared
Euclidean loss switches between $H$ and a single-edge deletion at
$r=2n-3$. For each fixed $r\ge3$ the eventual winner as $n$ increases
is $H$ for both losses. The extension to other exponents is raised
in~\cite[pp.~21--22]{M}. We use the six-family inclusion
\cite[Theorem~9.2]{M} for the joint range. For fixed $r$ we use
the template classification behind the squared-distance second place
in~\cite[Theorem~1.5]{M}. We transfer its limiting gap to an interval
of exponents by a trace-zero inequality.

For a first explanation of~\eqref{eq:scales}, $Z$ has two nonzero
spectral errors. Each of $I,H$ has two errors close to one and a third,
smaller error. Those small errors have respective sizes $2/(rn)$ and
$1/n$ to leading order. On the relevant scales the gain from reducing
the large errors is of order $p/r^2$. Equating each small error raised
to $p$ with this gain predicts both thresholds. Proving the table
requires more than these estimates. We prove strict monotonicity of
the critical exponent for the first comparison and control finite
differences of the second comparison uniformly down to one step in $n$.

\section{The three error vectors}\label{sec:errors}

Let $\err(G)$ be the multiset of absolute differences between
corresponding ordered eigenvalues of $G$ and $T$. We usually suppress
zeros and write $D_p(G)=D_p(G,T)$. Write $\M_N$ for all complete
multipartite graphs with any number of isolated vertices on $N$ vertices,
including the edgeless graph. There is no restriction on the number of
parts. We first record the elementary spectral calculation used below.

\begin{lemma}\label{lem:mesh}
Suppose $G\in\M_N$ has a complete multipartite core with part sizes
$a_1\le\cdots\le a_m$, $m\ge2$, all positive. Its spectrum is
\[
 \rho,\ \powlist 0{N-m},\ -b_1,\ldots,-b_{m-1},
 \qquad a_k\le b_k\le a_{k+1}.
\]
If $a_k<a_{k+1}$, then $b_k$ is the unique solution in the open gap of
\begin{equation}\label{eq:sec}
 F(t)=\sum_{\ell=1}^m\frac{a_\ell}{a_\ell-t}=1 .
\end{equation}
Furthermore $\rho=\sum b_k\le (1-1/m)\sum a_k$.
\end{lemma}

\begin{proof}
The adjacency matrix kills vectors supported on isolates or of sum
zero within one part. On vectors constant on each part and zero on
isolates it acts by $\mathbf 1 a^\top-\operatorname{diag}(a)$, where
$a=(a_1,\ldots,a_m)^\top$. For $\lambda=-t$ away from the poles,
the eigenvector equations give~\eqref{eq:sec}. Each distinct part
size of multiplicity $h$ contributes $h-1$ equal negative eigenvalues
by taking differences of cell indicators. The function $F$ increases
from $-\infty$ to $+\infty$ on each open gap, and from $0$ to $m$
on the interval from $-\infty$ to $0$. These account for all roots.
The trace gives the identity for $\rho$. With
$\bar a=m^{-1}\sum a_k$, concavity of $s/(s+\rho)$ gives
$1=F(-\rho)\le m\bar a/(\bar a+\rho)$, as required.
\end{proof}

In particular the spectrum of $T$ is $L,\powlist0{N-r},\powlist{(-n)}{r-1}$.
The following calculations include the quotient polynomials used in
\cite[Lemmas 7.1 and 10.1]{M}. We give the details to specify the
small roots and the cancellations used later.

\begin{lemma}\label{lem:iz}
The nonzero errors of $Z$ and $I$ are respectively
\[
 \err(Z)=\{d,d\},\qquad \err(I)=\{u,v,w\},\qquad
 w=u-v,\qquad 0<w<v<u<d<1 .
\]
Here $d,u,v\in(0,1)$ are determined by
\begin{align}
 d(N-d)&=L,\label{eq:d}\\
 g(u)&=g(-v)=0,\qquad
 g(t)=t^3-Nt^2+t+(r-2)n .\label{eq:g}
\end{align}
In particular $u>1/2$ and
\begin{align}
 Nw&=1+u^2-uv+v^2,\qquad (N+v)w=1+u^2,\label{eq:w}\\
 2(N-u-d)(d-u)&=(N-u)(1-u)^2 .\label{eq:du}
\end{align}
\end{lemma}

\begin{proof}
For $Z$ the only nonconstant gap gives $b_1=n-d$. Substituting
into~\eqref{eq:sec} gives
$(n-1)/(d-1)+(r-1)n/d=1$, hence~\eqref{eq:d}. Its positive
eigenvalue is $L-d$ by the trace. For $I$, put $t=n-b_k$ in each of
the two open gaps. We obtain
\[
 \frac{n-1}{t-1}+\frac{(r-2)n}{t}+\frac{n+1}{t+1}=1 .
\]
Clearing denominators gives~\eqref{eq:g}, with one root $u\in(0,1)$
and one $-v\in(-1,0)$. The positive eigenvalue is $L-u+v$.
Subtracting the equations for $u$ and $-v$ and dividing by $u+v$
gives~\eqref{eq:w}, so $w>0$. Equations~\eqref{eq:d}
and~\eqref{eq:g} give~\eqref{eq:du} by expansion, hence $u<d$.
Also $r(1-u^2)=2-(u+u^3)/n<2$, giving $u>1/2$.
Since $N\ge6$ and $u+1/u<5/2$,
$w/u=(u+1/u)/(N+v)<1/2$.
\end{proof}

\begin{lemma}\label{lem:h}
The nonzero errors of $H$ are $\{x,y,z\}$ with $x=y+z<d$,
$y,z>0$. Its three exceptional eigenvalues $L-x,y,-n+z$ are the roots
of
\begin{equation}\label{eq:h}
 h(t)=(t-L+n)(t^2-n+1)-L(n-1)t .
\end{equation}
They satisfy
\begin{align}
 (d-x)(N-x-d)(L-x)&=(n-1)(n-x),\label{eq:dx}\\
 z(N-x)(n+y)&=L .\label{eq:z}
\end{align}
\end{lemma}

\begin{proof}
Take the short part, the union of the full parts and the single vertex
as cells, in that order. The matrix on cell-constant vectors is
\[
 \begin{pmatrix}0&L&1\\ n-1&L-n&0\\ n-1&0&0\end{pmatrix}.
\]
Its characteristic polynomial is $h$. Differences between full
parts give $-n$ with multiplicity $r-2$, and sums zero within the
individual parts give $N-r-1$ zeros.
The signs of $h$ at $-n,0,1,L-1,L$ are respectively $-,+,-,-,+$,
by substitution and $L\ge2n$. Thus the three roots lie in
$(-n,0),(0,1),(L-1,L)$. Their sum gives $x=y+z$, so $0<z<x<1$.
Evaluating the factored polynomial at $-n$ gives~\eqref{eq:z}.
Finally,
\[
 h(t)=t\big(t^2-(L-n)t-L(n-1)\big)-(n-1)(t-L+n).
\]
The quadratic in parentheses has roots $L-d$ and $-n+d$.
At $t=L-x$ we obtain~\eqref{eq:dx}, which implies $x<d$.
\end{proof}

\section{Excluding the other graphs}\label{sec:red}

We state the finite result that supplies the multipartite part of the
exclusion. Write $e_1\ge e_2\ge\cdots\ge e_N$ for the elements of
$\err(G)$ rearranged in decreasing order, including zeros.
Put $\Q(t)=t^2-(2r+1)t+2(r-1)$ and define
\begin{equation}\label{eq:alpha}
 \alpha_r=
 \begin{cases}
 \sqrt{21}-4,&r=3,\\[2pt]
 \text{the smaller root of }\Q(t),&r\ge4 .
 \end{cases}
\end{equation}

\begin{theorem}[Sharp separation]\label{thm:sharp}
For all $r\ge3$, $n\ge2$, the graphs in $\M_N$ with $e_1<1$ are
exactly $T,I,Z$. Every other graph in $\M_N$ satisfies
\begin{equation}\label{eq:band}
 e_1\ge1,\qquad e_1+e_2\ge1+\alpha_r,\qquad e_1+e_2+e_3\ge2 .
\end{equation}
For each $r$ simultaneous equality is attained for some $n$, with
all remaining errors zero.
\end{theorem}

The proof is in Appendix~\ref{app:sharp}. For the unrestricted problem
only $e_1\ge1$ will be needed.

\begin{lemma}\label{lem:trace}
If $0<p\le1$ and $D_p(G)<2$, then $e_1<1$ and
$D_2(G)\le D_1(G)\le D_p(G)$.
\end{lemma}
\begin{proof}
The signed differences sum to zero. If one has magnitude at least
one, the others have total magnitude at least one. Their $p$th powers
also sum to at least one, since $t^p\ge t$ on $[0,1]$ and $t^p\ge1$
on $[1,\infty)$. This contradicts $D_p(G)<2$. The remaining inequalities
hold coordinate by coordinate.
\end{proof}

\begin{proposition}\label{prop:reduce}
There exists $K$ such that for all $r,n\ge K$ and all $0<p\le1$,
every graph $G\not\cong T$ with $D_p(G)<2$ is isomorphic to $I,Z$ or $H$.
Consequently these three graphs suffice to determine the minimum.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:trace} we may use Murakami's six-family inclusion
\cite[Theorem~9.2]{M}. For all sufficiently large $r,n$, any graph
with $D_2(G)\le2$ is isomorphic to one of
\[
 T,\quad I,\quad Z,\quad H,\quad
 U=K_{1,n-1,\powlist n{r-1}},\quad E^-,\quad E^+ ,
\]
where $E^-$ deletes one edge of $T$ and $E^+$ adds one edge within
a part. Theorem~\ref{thm:sharp} excludes $U$. The endpoints of the
added edge in $E^+$ are adjacent with identical neighbours outside
the pair. The difference of their coordinate vectors gives eigenvalue
$-1$, at distance at least one from every eigenvalue of $T$.

For $E^-$ use the subspace antisymmetric between the two affected
parts, taking a value $a$ on one endpoint and $b$ on the rest of its
part, their negatives on the opposite part and zero elsewhere. The
matrix on $(a,b)$ is
$\left(\begin{smallmatrix}0&-(n-1)\\-1&-(n-1)\end{smallmatrix}\right)$.
Its roots are $\eta$ and $1-n-\eta$, where
$\eta^2+(n-1)\eta-(n-1)=0$ and $1/2<\eta<1$.
If every error were less than one, these roots would be paired with
$0$ and $-n$, respectively. The two positive signed differences
would sum to one. Trace zero then forces $D_1(G)\ge2$.
This suffices for the exclusion, also following from the exact
Manhattan calculation in~\cite[Lemma~7.1]{M}.
Finally $D_p(Z)=2d^p<2$, so every minimizer is covered.
\end{proof}

\section{The critical exponent in the multipartite class}\label{sec:q}

The following statements hold without a lower cutoff on either
parameter beyond $r\ge3$, $n\ge2$.

\begin{theorem}\label{thm:convex}
For any strictly increasing convex $f\colon[0,\infty)\to\mathbb R$
with $f(0)=0$, put $D_f(G)=\sum_k f(e_k)$. For
$G\in\M_N$ outside $T,I,Z$ we have
\begin{equation}\label{eq:convex}
 D_f(I)<D_f(Z)=2f(d)<f(1)+f(\alpha_r)+f(1-\alpha_r)\le D_f(G).
\end{equation}
The last bound is best possible for each fixed $r$ uniformly in $n$.
\end{theorem}

\begin{proof}
Put $\alpha=\alpha_r$. Directly from~\eqref{eq:alpha},
\begin{equation}\label{eq:alpha-bracket}
 11/20<\alpha<1-1/r,\qquad \alpha_3<3/5 .
\end{equation}
Indeed $\Q$ decreases on $[0,1]$ and for $r\ge4$ its values at
$11/20$ and $1-1/r$ have opposite signs. We claim that $2d<1+\alpha$.
By~\eqref{eq:d}, $2r(1-d)=2-2d^2/n\ge2-d^2$.
For $r=3$ this implies $d<77/100$ by substitution. For $r\ge4$,
\[
 \Q(2d-1)=4d^2-6d+4r(1-d)\ge2d^2-6d+4>0 ,
\]
proving the claim. Convexity now gives $2f(d)<f(1)+f(\alpha)$.
Also $f(v)+f(w)\le f(v+w)=f(u)$ by taking chords from zero, so
$D_f(I)\le2f(u)<2f(d)$.

For the last inequality apply~\eqref{eq:band} to supporting lines of
$f$ at $(b_1,b_2,b_3)=(1,\alpha,1-\alpha)$.
Choose the left derivatives $s_k=f'_-(b_k)$, so
$s_1\ge s_2\ge s_3\ge0$. For $s_4=0$ we have
\[
 \sum_{k=1}^3 (f(e_k)-f(b_k))
 \ge\sum_{k=1}^3s_k(e_k-b_k)
 =\sum_{\ell=1}^3(s_\ell-s_{\ell+1})
   \sum_{k=1}^\ell(e_k-b_k)\ge0 .
\]
Sharpness follows from the simultaneous equality examples in
Theorem~\ref{thm:sharp}.
\end{proof}

\begin{theorem}\label{thm:q}
There is a unique $q=\qc\in(0,1)$ satisfying
\begin{equation}\label{eq:ratio}
 R(q)=2,\qquad R(p)=(u/d)^p+(v/d)^p+(w/d)^p .
\end{equation}
Among graphs in $\M_N$ other than $T$, the minimizer for $0<p<q$ is
uniquely $Z$. At $p=q$ precisely $Z$ and $I$ minimize. For $p>q$
the first two graphs in order are uniquely $I$ and $Z$.
Moreover $\qc$ decreases strictly in $n$ and increases strictly in $r$.
For every $r\ge4$ and $n\ge2$,
\begin{equation}\label{eq:log}
 \left|\log \qc+\qc\log\frac{rn}{2}
       -\log\frac{r^2 n}{n+2r}\right|\le\frac{12}{r}.
\end{equation}
\end{theorem}

\begin{proof}[Proof of the ranking]
For $0<p\le1$, all competitors outside $T,I,Z$ in $\M_N$
have $D_p\ge2>D_p(Z)$ by Theorem~\ref{thm:sharp} and
Lemma~\ref{lem:trace}. For $p\ge1$ use Theorem~\ref{thm:convex} with
$f(t)=t^p$. All three bases in~\eqref{eq:ratio} belong to $(0,1)$,
so $R$ is continuous and strictly decreasing, with $R(0)=3$ and
$R(1)=2u/d<2$. Since $D_p(I)-D_p(Z)=d^p(R(p)-2)$, this proves the
ranking and uniqueness of $q$.
\end{proof}

\subsection{Increasing the part size}\label{sec:dec}

Fix $r$ and let $b=1-1/r$. By~\eqref{eq:d},
\[
 d-b=d^2/N,\qquad d^2<b .
\]
The second assertion follows from $N(1-d)=n-d^2>1>d$.
As $n$ increases, $d$ decreases strictly, since $t-t^2/N$ is
increasing in both $t\in(0,1)$ and $N$. We next show that $u/d$
also decreases. For $0<a\le1$ eliminate $N$ from~\eqref{eq:g} to write
\[
 \cF(a,d)=-\frac{g(ad)}{N}
   =d^2a^2(1-a)+bda^3-a+\frac{ba}{d}-(2b-1).
\]
For two possible values $d>D$ the divided difference in the second
variable is
\[
 a\left((d+D)a(1-a)+ba^2-\frac b{dD}\right)<0 ,
\]
because $2a(1-a)+a^2\le1<b/(dD)$. At the old zero $a=u/d$ the
new value is positive. For each $n$ the function $\cF$ is negative
below its unique zero in $(0,1)$ and positive above it,
by Lemma~\ref{lem:iz} and $g(0)>0$. Thus $u/d$ and $u$ decrease.
On the other hand $v$ increases since
$r(1-v^2)=2+(v+v^3)/n$. For $0<p\le1$ use
\[
 R(p)=(u/d)^p\big(1+(v/u)^p+(1-v/u)^p\big).
\]
The ratio $v/u$ increases in $(1/2,1)$, where
$a^p+(1-a)^p$ is nonincreasing by concavity. Hence $R(p)$ decreases
strictly with $n$. Evaluating at the old critical exponent proves
$\smash{q_{r,n+1}<q_{r,n}}$.

\subsection{Increasing the number of parts}\label{sec:inc}

Fix $n$. As $r$ increases, $d,u,v$ all increase strictly.
For $d$ this follows by comparing $r(1-d)=1-d^2/n$ at the old root.
For $u$ use $r(1-u^2)=2-(u+u^3)/n$, and for $v$ use the preceding
equation for $v$. In each case the left side minus the right side
is positive at the old root after increasing $r$, negative at one
and has a unique zero in $(0,1)$.

Both the relative small error and the deficit normalized by this
error are useful. Define
\[
 t=\frac wu,\qquad a=\frac ud,\qquad k=\frac{1-a}{t}.
\]
Then $t=(u+1/u)/(N+v)$ decreases strictly. We claim the same for $k$.
By~\eqref{eq:g}--\eqref{eq:du},
\begin{equation}\label{eq:k}
 k=\frac12\left(\frac1d+\frac1{N-u-d}\right)
    \frac{u(1-u)}{1+u}
    \frac{2n-u-u^3}{1+u^2-uv+v^2}.
\end{equation}
All factors are positive and decrease strictly. Indeed $N$ increases
by at least two, $u>1/2$, and $u^2-uv+v^2$ increases since its two
partial derivatives are positive along the segment between the old and
new points, where $v<u<2v$. This proves the claim. It also gives
$a=1-kt$ strictly increasing.

For a fixed $0<p\le1$ set
\[
 S_p(a)=\frac{1-a^p}{1-a},\qquad
 B_p(t)=t^{p-1}-S_p(1-t).
\]
Both are nonincreasing on $(0,1)$ by concavity. The identity
\begin{equation}\label{eq:balance}
 R(p)-2=a^p t\left(B_p(t)-\frac{2kS_p(a)}{a^p}\right)
\end{equation}
separates the effects of the two ratios. As $r$ increases, the
parenthesis increases strictly. For $p$ equal to the old critical
exponent it becomes positive, so $q_{r+1,n}>q_{r,n}$.

\subsection{A uniform estimate}\label{sec:log}

We prove~\eqref{eq:log} including the case of small $n$. Let
\[
 X=\frac{rn}{2},\qquad Y=\frac{r^2n}{n+2r},\qquad
 A=r(1-u),\quad W=Xw,\quad J=2r^2(d-u).
\]
The identities of Lemma~\ref{lem:iz} give
\begin{equation}\label{eq:bounds}
 1-\frac1n\le A\le 1+\frac1r,\qquad
 1-\frac2r\le v,\qquad
 1-\frac2r\le W\le1,\qquad
 1-\frac2n\le J\le1+\frac4r .
\end{equation}
Here are details. From $A(1+u)=2-(u+u^3)/n$ we get $A\le4/3$ and
$A-1\le(1-u)/(1+u)\le1/r$. The reverse bound follows from
$1-A\le(u+u^3)/(n(1+u))\le1/n$. Similarly
$r(1-v^2)=2+(v+v^3)/n\le2(1+v)$. For $W$, use
$2(1-W)=1-u^2+vw$, with $r(1-u^2)\le2$ and $rw\le2/n$.
Finally~\eqref{eq:du} gives
\[
 J=A^2\left(1+\frac d{N-u-d}\right).
\]
Use $N-u-d\ge4r/3$ to get $r(J-A^2)\le4/3$, and
$r(A^2-1)\le A+1\le7/3$. This proves~\eqref{eq:bounds}.

Put $E=Y(2d-u-v)$. Since $E=(nJ+2rW)/(n+2r)$, we have
\[
 1-3/r\le E\le 1+4/r=:C .
\]
For $0<a<b\le1$ and $0<p\le1$ the mean value theorem gives
\begin{equation}\label{eq:secant}
 p(b-a)\le b^p-a^p\le p(b-a)/a .
\end{equation}
Applying this at $p=q$ to $w^q=(d^q-u^q)+(d^q-v^q)$ yields
\[
 E\le S:=Yw^q/q\le E/v\le C^2,\qquad C^{-1}\le W^q\le1 ,
\]
where we used $1-2/r\ge C^{-1}$ for $r\ge4$.
Now $\log S\ge\log(1-3/r)\ge-12/r$ by
$\log(1-b)\ge-b/(1-b)$ for $0<b<1$. Also
$\log S\le8/r$ and $\log(W^q)\ge-4/r$. Taking their difference gives
\[
 \log(W^q)-\log S=\log q+q\log X-\log Y ,
\]
which proves~\eqref{eq:log} and finishes Theorem~\ref{thm:q}.

\section{Locating the two transitions}\label{sec:locations}

In this section $0<p<1$ is fixed unless indicated otherwise.
All joint limits mean $r,n\to\infty$ with no comparison between the
two rates of growth.

\subsection{The first comparison}

For $X,Y$ as in Section~\ref{sec:log}, the function
$a\mapsto\log(a X^a/Y)$ is strictly increasing for $a>0$.
At $a=\qc$ its absolute value is at most $12/r$.
For any fixed $c>0$, take $n$ to be either integer rounding of
$c r^{2/p-1}$. Then
\begin{equation}\label{eq:first}
 \frac{pX^p}{Y}
 =p\left(\frac{n}{2r^{2/p-1}}\right)^p+pX^{p-1}
 \longrightarrow p(c/2)^p .
\end{equation}
Thus $Z$ beats $I$ at this size for all sufficiently large $r$ if
$c<2p^{-1/p}$, and $I$ beats $Z$ if $c>2p^{-1/p}$.
The strict decrease of $\qc$ in $n$ makes this a single transition.

\subsection{The second comparison}

Define $\Delta_p(r,n)=D_p(H)-D_p(I)$. To keep the small terms separate,
write
\begin{align}
 \Delta_p(r,n)&=P_p(r,n)-B_p^*(r,n),\label{eq:gap}\\
 P_p(r,n)&=z^p-(x^p-y^p)-w^p+(u^p-v^p),\notag\\
 B_p^*(r,n)&=2(u^p-x^p).\notag
\end{align}

\begin{lemma}\label{lem:second}
In the joint limit,
\[
 n^p P_p(r,n)\longrightarrow1,\qquad
 r^2 B_p^*(r,n)\longrightarrow p .
\]
\end{lemma}
\begin{proof}
From~\eqref{eq:bounds}, $u,v,d\to1$, $nw\to0$ and
$r^2(d-u)\to1/2$. Equations~\eqref{eq:dx} and~\eqref{eq:z} give
\begin{align*}
 r^2(d-x)&=
 \frac{(1-1/n)(1-x/n)}
 {(1-1/r-x/N)(1-(x+d)/N)}\longrightarrow1,\\
 nz&=\frac{1-1/r}{(1-x/N)(1+y/n)}\longrightarrow1 .
\end{align*}
Consequently $x,y\to1$ and $r^2(u-x)\to1/2$. Applying
\eqref{eq:secant} to $x,u$ gives the second assertion. For the first,
$n^p z^p\to1$ and $n^p w^p\to0$. The increments $x^p-y^p$ and
$u^p-v^p$ are eventually at most $2z$ and $2w$ respectively by
\eqref{eq:secant}. Since $n^{p-1}\to0$, both increments vanish on
multiplication by $n^p$.
\end{proof}

At either integer rounding of $c r^{2/p}$, $c>0$, it follows that
\begin{equation}\label{eq:second}
 n^p\Delta_p(r,n)\longrightarrow 1-pc^p .
\end{equation}
This limit alone does not exclude multiple crossings when $c$ is
close to $p^{-1/p}$. We next compare arbitrary integer sizes, with
explicit dependence on their reciprocal difference.

\begin{lemma}[Strict decrease]\label{lem:norev}
For each fixed $0<p<1$ there is $K_p$ such that
$\Delta_p(r,m)<\Delta_p(r,n)$ whenever $r,n\ge K_p$ and $m>n$.
\end{lemma}

\begin{proof}
Use subscripts $n,m$ on the roots, holding $r$ fixed. Put $t=1/n$,
$s=1/m$, $\delta=t-s>0$. We may take $r,n\ge8$ and assume, at both
sizes, $y,v>1/2$ and $z\le1/8$. By the preceding joint limits and
$0<p<1$, we can also require
\begin{equation}\label{eq:range}
 p r^p\ge64,\qquad A_0:=p t^{p-1}\ge32.
\end{equation}
We first establish the root estimates
\begin{align}
 x_n&>x_m,\qquad z_n-z_m\ge\delta/4,\label{eq:root1}\\
 0<u_n-u_m&\le 4\delta/r,\qquad
 0<v_m-v_n\le 4\delta/r .\label{eq:root2}
\end{align}

For $C(a)=a+a^3$ put $C[a,b]=1+a^2+ab+b^2$. On $[0,1]$,
$C\le2$ and $C[a,b]\le4$. Substitution in~\eqref{eq:h} gives
\begin{align*}
 r(r-1)x_n&=r(r-2)+tF_1(x_n)-t^2 C(x_n),
 & F_1(a)&=ra(2a-1)+1+2a-a^2,\\
 rz_n&=tF_2(z_n)-t^2 C(z_n),
 & F_2(a)&=r-1-(r-2)a+(r+1)a^2 .
\end{align*}
For either row let $a$ and $b$ denote the corresponding values at
$n$ and $m$, and $M$ the coefficient $r(r-1)$ or $r$. Subtraction gives
\begin{equation}\label{eq:diff}
 (a-b)\big(M-tF_i[a,b]+t^2 C[a,b]\big)
 =\delta\big(F_i(b)-(t+s)C(b)\big),
\end{equation}
where $F_i[a,b]$ is the polynomial divided difference, extended to
$a=b$. In the first row $F_1[a,b]=(2r-1)(a+b)-r+2\le4r$,
so the left coefficient is positive. The right coefficient is positive
since $b>1/2$ gives $F_1(b)\ge1$ and $(t+s)C(b)\le1/2$.
In the second row $0\le -F_2[a,b]=r-2-(r+1)(a+b)\le r$.
Hence the left coefficient lies in $[r,2r]$, and the right one is
at least $r-1-(r-2)/8-1/2\ge r/2$. This proves~\eqref{eq:root1}.
For $u$ and $v$ the equations are
$r(1-u_n^2)=2-tC(u_n)$ and $r(1-v_n^2)=2+tC(v_n)$.
Subtracting at the two sizes yields
\begin{align*}
 (u_n-u_m)\big(r(u_n+u_m)-t C[u_n,u_m]\big)&=\delta C(u_m),\\
 (v_m-v_n)\big(r(v_n+v_m)+t C[v_n,v_m]\big)&=\delta C(v_m).
\end{align*}
Both left coefficients are at least $r/2$, giving~\eqref{eq:root2}.

We now compare the losses. For $0<b<a$, concavity and
$(b/a)^p\ge b/a$ give
\begin{equation}\label{eq:powdiff}
 p a^{p-1}(a-b)\le a^p-b^p\le a^{p-1}(a-b).
\end{equation}
We have $w_n\ge t/r$ by~\eqref{eq:w} and
$0<w_n-w_m\le8\delta/r$ by~\eqref{eq:root2}. Thus
\[
 w_n^p-w_m^p\le 8r^{-p}t^{p-1}\delta\le A_0\delta/8 .
\]
The $u$ term decreases by at most $8\delta/r\le\delta$, and the $v$
term increases. For $H$, the $x$ term decreases, and
$y_m-y_n\le z_n-z_m$ bounds any increase in the $y$ term by
$2(z_n-z_m)$ using~\eqref{eq:secant}. Also $z_n\le t$
by~\eqref{eq:z}. It follows from~\eqref{eq:powdiff} that
\[
 \Delta_p(r,n)-\Delta_p(r,m)
 \ \ge\ \left(\frac{A_0-2}{4}-1-\frac{A_0}{8}\right)\delta>0
\]
by~\eqref{eq:range}. This handles $m=n+1$ as well.
\end{proof}

\subsection{Proofs of the unrestricted results}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $n_0$ large enough for Proposition~\ref{prop:reduce} and
Lemma~\ref{lem:norev} to apply once $r\ge n_0$.
For all sufficiently large $r$ define
\[
 i=\min\{n\ge n_0:\qc\le p\},\qquad
 j=\min\{n\ge n_0:\Delta_p(r,n)\le0\}.
\]
Both minima exist by~\eqref{eq:first} and~\eqref{eq:second}.
By strict decrease, the respective comparisons are strict on each
side of the designated integer. Taking constants $c$ arbitrarily
close to the two critical values on both sides in
\eqref{eq:first} and~\eqref{eq:second} gives~\eqref{eq:scales}
by squeezing. In particular $i\to\infty$ and $j/i\sim r/2$.
Thus $n_0<i$ and $i+1<j$ eventually. Below $i$ we have
$D_p(Z)<D_p(I)<D_p(H)$. Between $i$ and $j$ both comparisons
favour $I$. Above $j$ we have $D_p(H)<D_p(I)<D_p(Z)$.
At a transition just one of the comparisons can be an equality.
Proposition~\ref{prop:reduce} completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:manhattan}]
The three losses at $p=1$ are $2d$, $2u$ and $2x$ for $Z,I,H$, respectively.
Lemma~\ref{lem:iz} gives $u<d<1$. To compare $x$ with $u$ at all
sizes, substitute $L-u$ in~\eqref{eq:h}. The polynomial identity
\[
 (1+u)^2 h(L-u)+(n-u)(2nu-1-u^2)
 =\big((L-u)(1+u)+n-u\big)g(u)
\]
has zero right side. Since $1/2<u<1$ and $n\ge2$, we get
$2nu>2>1+u^2$, hence $h(L-u)<0$. We have $L-u>1>y$, so $L-u$ lies
strictly below the largest root $L-x$. This gives $x<u$.
Proposition~\ref{prop:reduce} establishes the unrestricted statement.
\end{proof}

\section{The first relative corrections}\label{sec:refine}

We now work along sequences on which $r\to\infty$ and $n/r\to\infty$.
This includes both transitions and their immediate predecessors by
\eqref{eq:scales}. The leading approximations $A,B$ and the common
correction term $C$ are those of Theorem~\ref{thm:refined}. Write
$\delta=1/r$ and normalize the two small errors by
\[
 W=Nw/2,\qquad F=nz .
\]
Define four normalized power differences
\begin{align*}
 X_p&=\frac{2r^2}{p}(d^p-u^p), &
 Y_p&=\frac{2r^2}{p}(u^p-x^p),\\
 U_p&=\frac{N}{2p}(u^p-v^p), &
 V_p&=\frac{n}{p}(x^p-y^p).
\end{align*}

\begin{lemma}\label{lem:refine}
Along these sequences, $U_p,V_p\to1$ and
\begin{align}
 W,\ F&=1-\delta+o(\delta),\label{eq:smallrates}\\
 X_p,\ Y_p&=1+(2-p)\delta+o(\delta).\label{eq:largerates}
\end{align}
Each expansion holds separately for both quantities on its left.
\end{lemma}
\begin{proof}
Put $s=r(1-u)$. The equation for $u$ gives
\[
 s(1+u)=2-\frac{u+u^3}{n},\qquad
 r(s-1)=\frac{s-(r/n)(u+u^3)}{1+u}.
\]
Thus $s\to1$ and $s=1+\delta/2+o(\delta)$.
By Lemma~\ref{lem:second} and its proof, $d-u$ and $d-x$ are
$O(\delta^2)$, while $w,z=O(1/n)=o(\delta)$. Hence $u,v,d,x,y$
all equal $1-\delta+o(\delta)$. Equations~\eqref{eq:w} and~\eqref{eq:z}
give
\[
 W=\frac{1+u^2}{2(1+v/N)},\qquad
 F=\frac{1-\delta}{(1-x/N)(1+y/n)} ,
\]
proving~\eqref{eq:smallrates}. The mean value theorem now gives
$U_p,V_p\to1$. By~\eqref{eq:du} and~\eqref{eq:dx},
\begin{align*}
 2r^2(d-u)&=s^2\,\frac{1-u/N}{1-(u+d)/N}
             =1+\delta+o(\delta),\\
 r^2(d-x)&=\frac{(1-1/n)(1-x/n)}
 {(1-\delta-x/N)(1-(x+d)/N)}=1+\delta+o(\delta).
\end{align*}
Consequently $2r^2(u-x)=1+\delta+o(\delta)$ as well.
Passing to each power difference divided by $p$ introduces the factor
$\xi^{p-1}=1+(1-p)\delta+o(\delta)$ at an intermediate point
$\xi=1-\delta+o(\delta)$. Multiplication gives~\eqref{eq:largerates}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refined}]
Use the following two rows, one at a time. Here $M$ denotes the leading
size, $k$ the cut and $E$ the indicated scaled loss difference.
\[
\begin{array}{c@{\quad}ccccc}
\toprule
 k & M & K & P & Q & E\\
\midrule
 i & A & 2/r & X_p & U_p & (N/2)^p\big(D_p(I)-D_p(Z)\big)\\
 j & B & (2/r)^p & Y_p & V_p-2U_p/r & n^p\big(D_p(H)-D_p(I)\big)\\
\bottomrule
\end{array}
\]
Set $t=n/M$. Direct substitution gives the exact identity
\begin{equation}\label{eq:normal}
 E=P(1-t^p)-KJ-Ct^{p-1}Q ,
\end{equation}
where
\[
 J=\begin{cases}
 \dfrac r2(X_p-W^p),& k=i,\\[4pt]
 (r/2)^p(Y_p-F^p)+W^p,& k=j .
 \end{cases}
\]
Indeed $pB^p=r^2$ and $A=2B/r$. In the first row $t^p=p(N/2)^p/r^2$
and $C/t=2r/n$. In the second $t^p=pn^p/r^2$ and $C/t=r^2/n$.
These identities give the two $t$-dependent terms of~\eqref{eq:normal}.
The constant terms $P-KJ$ are $W^p$ and $F^p-(2/r)^pW^p$, respectively.

For either row and any sequence with $t\to1$, Lemma~\ref{lem:refine}
gives $P,Q,J\to1$. In fact $X_p-W^p$ and $Y_p-F^p$ both equal
$2/r+o(1/r)$, so the first term of the second $J$ tends to zero.
Choose $\xi$ between $1$ and $t$ with $1-t^p=p\xi^{p-1}(1-t)$,
taking $\xi=1$ when $t=1$. For all sufficiently large $r$ we have
$P>0$. Consequently $E\le0$ is equivalent to
\begin{equation}\label{eq:boundcut}
 \frac{1-t}{(K+C)/p}\le
 \frac{KJ+Ct^{p-1}Q}{K+C}\,\frac{1}{P\xi^{p-1}} .
\end{equation}
The right side tends to one, since the first factor is a weighted
mean of two quantities tending to one.

At $n=k$ the inequality holds. At $n=k-1$ it fails strictly. In both
cases $t\to1$ by~\eqref{eq:scales}. The difference of the left sides is
\[
 \frac{p}{M(K+C)}\le \frac{p}{MC}\longrightarrow0 ,
\]
since $AC=2r$ and $BC=r^2$. Squeezing between these two tests proves
\eqref{eq:refined}, including the case of a tie at the cut.
\end{proof}

\section{A fixed number of parts}\label{sec:fixed}

Here we prove Theorem~\ref{thm:fixed}. The normalization by two in
the following comparison reflects the zero sum of the signed spectral
differences. The case of the Manhattan and squared Euclidean losses
is closely related to~\cite[Lemma~5.4]{M}.

\begin{lemma}\label{lem:radius}
If $0<p\le1$, $q\ge p$ and $c>0$, then
\[
 D_p(G,T)<2c^p\quad\Longrightarrow\quad D_q(G,T)<2c^q .
\]
Consequently, if $0<p_0\le p\le1$ and
$D_{p_0}(J,T)<2c^{p_0}$ while $D_2(G,T)\ge2c^2$, then
$D_p(J,T)<D_p(G,T)$.
\end{lemma}
\begin{proof}
Divide all signed differences by $c$. They still sum to zero.
By the argument of Lemma~\ref{lem:trace} all the normalized magnitudes
are less than one. Raising the exponent to $q$ can only decrease
their power sum. For the second assertion apply the implication at
$p_0,p$ to $J$ and its contrapositive at $p,2$ to $G$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Fix $r\ge3$ and put
\[
 a=\frac{r-2}{r-1},\qquad s=\sqrt{\frac{r-2}{r}},\qquad
 b_0=\frac{r-1}{r}.
\]
Then $0<a<s<b_0<1$ by $(r-1)^2=r(r-2)+1$. As $n\to\infty$,
the equations for $u,v$ give $u,v\to s$ and $w\to0$. The first
equation for $x_n$ in the proof of Lemma~\ref{lem:norev} gives
$x\to a$, since $x$ stays in $(0,1)$ and $r$ is fixed.
Also $z\le1/n$ and $y=x-z\to a$. Thus for each fixed $q>0$,
\begin{equation}\label{eq:fixed}
 D_q(H,T)\longrightarrow2a^q,\qquad
 D_q(I,T)\longrightarrow2s^q .
\end{equation}
Choose $c_1\in(a,s)$. Applying Lemma~\ref{lem:radius} with $J=H$,
$G=I$ and $c=c_1$ proves $D_p(H,T)<D_p(I,T)$ for every $p\in[p_0,1]$
once $n$ is sufficiently large. Only the two fixed exponents $p_0$
and $2$ are needed in~\eqref{eq:fixed}.

For the remaining graphs we need a strict gap in the limit. We
spell out where the fixed-$r$ results of~\cite{M} enter. By
\cite[Theorem~1.4]{M}, for $n$ sufficiently large, every graph with
$D_2(G,T)\le4$ belongs to one of finitely many templates. In each
template the part sizes are $n+\alpha_j$ for fixed integers $\alpha_j$,
with a fixed number of additional vertices, fixed adjacencies among
them and fixed complete or empty adjacencies to each part. By
\cite[Theorem~4.1]{M} the squared loss of each template has a limit.
By \cite[Theorem~5.5]{M}, any template with limit at most $2s^2$
eventually gives only copies of $T,H,I$.

Choose $s<c_2<b_0$ so close to $s$ that every template in the finite
list with limit greater than $2s^2$ has limit strictly above $2c_2^2$.
This is possible even if that sublist is empty. For sufficiently large
$n$, every graph outside $T,H,I$ therefore has $D_2(G,T)\ge2c_2^2$.
Since $D_{p_0}(I,T)\to2s^{p_0}<2c_2^{p_0}$,
Lemma~\ref{lem:radius} with $J=I$ proves the second comparison uniformly
on $[p_0,1]$.

When $p=1$, Theorem~\ref{thm:manhattan} already gives the ordering for
$r,n\ge K$ for some $K$. Take the maximum of $K$ and the finitely many
cutoffs just obtained for $3\le r<K$ with $p_0=1$. This gives the
asserted cutoff independent of $r$.
\end{proof}

\section{A numerical illustration and verification}\label{sec:illustration}

For $p=1/2$, Theorem~\ref{thm:refined} gives
\[
 1-\frac{i}{8r^3}\sim\frac4r,\qquad
 1-\frac{j}{4r^4}\sim\frac{2\sqrt2}{\sqrt r}.
\]
This difference in rates is visible in Table~\ref{tab:half}.
At $r=256$, for example, the relative deficits in the two local
comparisons are about $0.0156$ and $0.1819$, respectively.

\begin{table}[ht]
\centering
\caption{Adjacent integer comparisons of $Z,I,H$ at $p=1/2$.
The letters in each order run from smaller to larger loss.}
\label{tab:half}
\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$r$ & $i'$ & $i'/(8r^3)$ & $j'$ & $j'/(4r^4)$\\
\midrule
16   & $25\,176$ & 0.768311 & $84\,137$ & 0.320957\\
64   & $1\,968\,504$ & 0.938656 & $42\,692\,535$ & 0.636168\\
256  & $132\,130\,296$ & 0.984447 & $14\,055\,127\,573$ & 0.818116\\
1024 & $8\,556\,419\,064$ & 0.996098 & $4\,002\,225\,388\,940$ & 0.910001\\
4096 & $549\,219\,098\,616$ & 0.999024 & $1\,075\,640\,325\,408\,624$ & 0.955361\\
\bottomrule
\end{tabular}
\smallskip

$ i'-1:\ ZIH\qquad i':\ IZH\qquad j'-1:\ IHZ\qquad j':\ HIZ $
\end{table}

The ancillary program \tool{brackets.py} checks these four strict
orders in each row using only integers. It bisects the root intervals
from Lemmas~\ref{lem:iz} and~\ref{lem:h} on the grid of denominator
$Q=2^{240}$, enclosing each of $d,u,v,x,y,z$ between consecutive
grid points or identifying it exactly. Subtraction encloses $w$.
For $[a/Q,b/Q]$ the square root lies in
\[
 \frac1Q\big[\,\lfloor\sqrt{aQ}\rfloor,\ \lfloor\sqrt{bQ}\rfloor+1\,\big].
\]
The resulting loss intervals are disjoint in every reported comparison.
The search for neighboring integers does not require monotonicity.
The entries $i',j'$ certify local comparisons of three graphs only.
We make no claim that the unspecified size cutoffs in
Theorem~\ref{thm:main} hold in any particular row. The table plays
no part in the proofs.

\subsection{Scope of the Lean verification}

The formalization in \tool{SpectralSwitch.lean} starts from finite
simple graphs and the ordered eigenvalues of their real adjacency
matrices. The multipartite representation uses optional part labels,
where an absent label denotes an isolate. The representation and part of
the matrix factorization code adapt the tripartite development in~\cite{W}.
The eigenvalue comparisons, the two monotonicity arguments, the limits
and the integer transition statements are formalized. The code uses
$A$ for $I$ and $B$ for $Z$ in graph-level statements. The following
names are in the namespace \tool{SpectralSwitch}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected declarations\\
\midrule
Theorem~\ref{thm:main} & \tool{two_switches}, \tool{Diagram}\\
Theorem~\ref{thm:refined} & \tool{precise_transitions}, \tool{deficit}\\
Theorem~\ref{thm:manhattan} & \tool{Contenders.manhattan_order}, \tool{manhattan_top_three}\\
Theorem~\ref{thm:fixed} & \tool{fixed_pair}, \tool{manhattan_uniform}\\
Lemma~\ref{lem:radius} & \tool{radius_inclusion}, \tool{radius_order}\\
Theorem~\ref{thm:sharp} & \tool{sharp_partials}, \tool{unit_ball}, \tool{sharp_witness}\\
Theorem~\ref{thm:convex} & \tool{convex_order}, \tool{sharp_convex}\\
Theorem~\ref{thm:q} & \tool{finite_classification}, \tool{threshold_change}, \tool{threshold_bound}\\
Monotonicity & \tool{threshold_down}, \tool{threshold_up}, \tool{Instance.no_reversal}\\
Transition sizes & \tool{first_location}, \tool{second_location}\\
\bottomrule
\end{tabular}
\end{center}

Murakami's Lean companion~\cite{M} uses Boolean adjacency functions
for its theorem \tool{six_family_reduction} in the namespace
\tool{UnifiedSpectralRigidityLean.V05}. We identify the characteristic
polynomials and ordered spectra, transport the graph families and
derive \tool{joint_reduction}. Thus no structural hypothesis remains
in \tool{precise_transitions} or \tool{manhattan_top_three}.
The proof of \tool{Fixed.gap_above_move} in Theorem~\ref{thm:fixed}
uses three more imported results, \tool{uniform_stability},
\tool{template_sqL2_limit} and \tool{first_two_limits}.
The proof of~\eqref{eq:band} first finds witnesses among the unsorted
errors, then proves the three bounds for the decreasing rearrangement.
The convex comparison uses secant slopes. The existence of the four graph models
is formalized in \tool{contender_exists}.

The ancillary directory pins Lean and Mathlib to version 4.19.0 and
the imported project to the revision cited in~\cite{M}. From that
directory, with Lean's toolchain manager and Python 3.10 or later, run
\begin{verbatim}
lake exe cache get
lake build +UnifiedSpectralRigidityLean.V05.Final:olean
lake env python verify.py
\end{verbatim}
The final command compiles the proof, checks the axiom reports, replays
the new safe, total declarations with the Lean kernel and reproduces
the table with \tool{brackets.py}. The reports cover every public theorem
in the file and the four imported results just named. Only \tool{propext},
\tool{Classical.choice} and \tool{Quot.sound} occur. Kernel replay starts
from the imported environment. The integer interval computation is
separate from the formal proof.

\appendix
\section{Proof of the sharp separation theorem}\label{app:sharp}

Fix $\alpha=\alpha_r$. We will find one of the following witnesses
among the absolute errors, with different entries understood as
different positions even if they have the same value.
\begin{enumerate}
\item One error is at least two.
\item Two errors are at least one each.
\item Three errors $X,Y,Z'$ satisfy $X\ge1$, $Y\ge\alpha$ and
      $X+Y+Z'\ge2$.
\end{enumerate}
Each alternative implies~\eqref{eq:band} by taking the largest
entries. The notation $a_k,b_k,\rho,F$ is from Lemma~\ref{lem:mesh}.
The core has $m$ parts, with $\sum a_k\le rn$. An edgeless graph
has an error of size $L$. If $2\le m<r$, some $-n$ is paired with
zero. If $m\ge r+2$, at least two extra negative eigenvalues are
paired with zeros, each of magnitude at least one. It remains to
consider $m=r+1$ and $m=r$.

\subsection{One extra part}

The extra negative eigenvalue gives the error $b_1\ge1$.
Assume $b_1<2$ and $|b_k-n|<1$ for $2\le k\le r$, since otherwise
one of the first two alternatives holds. Then $a_1=1$.
For $2\le k\le r$, interlacing gives $a_k\le n$ and
$a_{k+1}\ge n$ by integrality. Thus the list has the form
\[
 1,\ b,\ \powlist n{r-2},\ c,\qquad b\le n-1,\quad c\ge n,
\]
where $b\le n-1$ uses the vertex budget. If $b\le n-2$, then
$F(n-1)\ge-1-b+n\ge1$ since the two small terms are at least
$-1,-b$ and there is at least one part of size $n$. Monotonicity on
the gap gives $b_2\le n-1$, a contradiction. Thus $b=n-1$ and
$c=n$, which gives $U$.

Put $b_2=n-a$, $0<a<1$. The equation for this gap gives
\[
 \frac{(r-1)n}{a}=1+\frac{n-1}{1-a}+\frac1{n-1-a}
             \le1+\frac n{1-a}.
\]
Hence $(r-1)(1-a)\le a+a(1-a)/n\le a+a(1-a)/2$,
or $\Q(a)\le0$, with equality for $n=2$. We get $a\ge\alpha$,
also for $r=3$ since $Q_3(3/5)>0$ and $\alpha_3<3/5$.
By the trace, the three errors are $b_1,a,b_1-a$ and sum to $2b_1$.
This proves the third alternative. When $r\ge4$ and $n=2$, $b_1=1$
and $a=\alpha$, giving simultaneous equality for
$K_{1,1,\powlist2{r-1}}$.

\subsection{The first gap when there are exactly \texorpdfstring{$r$}{r} parts}

We claim that $b_1\le n-1$ unless the graph is $T,I$ or $Z$.
Suppose $b_1>n-1$. Write $a,b,c$ for the first three sizes.
Then $b\ge n$. If $a\ge n-1$, the vertex budget gives precisely
the three listed possibilities. Otherwise $a\le n-2$ and
$a+b+c\le3n$. Put
\[
 P=n-1-a,\qquad B=b-n+1,\qquad C=c-n+1 .
\]
These are positive integers, with $B+C\le P+3\le4P$.
Consequently $1/B+1/C\ge4/(B+C)\ge1/P$. Thus
\[
 F(n-1)=r+(n-1)\sum_{k=1}^r\frac1{a_k-(n-1)}\ge r,
\]
which places $b_1$ at or below $n-1$ and proves the claim.

For a graph outside the three exceptions, assume $n-b_1<2$ and
$|n-b_k|<1$ for $k\ge2$ as before. Integrality and interlacing now
give a list of the form
\[
 a,\ b,\ \powlist n{r-3},\ c,\qquad n-1\le b\le n,\quad c\ge n .
\]
Here $b\ge n-1$ follows from $b\ge b_1>n-2$. Let $y=b_{r-1}$
and $e=L-\rho\ge0$. All $b_k$ other than the last are at most $n$.
By the trace,
\begin{equation}\label{eq:couple}
 e+y-n=\sum_{k=1}^{r-2}(n-b_k)\ge n-b_1\ge1 .
\end{equation}
The three errors $n-b_1,e,|y-n|$ therefore suffice as soon as
$\max(e,y-n)\ge\alpha$. If there is an isolate,
Lemma~\ref{lem:mesh} gives $e\ge1-1/r>\alpha$.
Otherwise $a+b+c=3n$ and $c\ge n+2$. Indeed $a\le n-1$ and
$c\le n+1$ would force $(a,b,c)=(n-1,n,n+1)$, already excluded.

\subsection{The last gap and the tripartite equality case}

It suffices to show $F(n+\alpha)\le1$, which places $y$ at least
at $n+\alpha$. The term from $c$, after subtracting one, is
\[
 \frac{n+\alpha}{c-n-\alpha}\le\frac{n+\alpha}{2-\alpha}.
\]
All other terms are negative. If $r\ge4$, the $r-3$ displayed
copies of $n$ suffice, since
\[
 \frac{n+\alpha}{2-\alpha}\le(r-3)\frac n\alpha.
\]
For $r=4$ this follows by $\alpha<3/4$ and $n\ge2$. For $r\ge5$
use $\alpha<1$ and $n+1\le2n$.

Suppose $r=3$. When $b=n$, the same estimate with a single full
part follows from $\alpha<3/5$. Otherwise $b=n-1$. If also $a=n-1$
and $n\ge3$, we use
\[
 \frac{n+\alpha}{2-\alpha}\le\frac{2(n-1)}{1+\alpha}.
\]
After clearing denominators the difference of the right and left
numerators is $3(n-3)(1-\alpha)$, using $\alpha^2+8\alpha=5$.
For $n=3$ the list is $(2,2,5)$, with $b_1=2$ and $y=3+\alpha$.
The errors are exactly $1,\alpha,1-\alpha$, proving the remaining
sharpness assertion.

If $a<b=n-1$ and $n\ge4$, then $c\ge n+3$ and
\[
 \frac{n+\alpha}{3-\alpha}\le\frac{n-1}{1+\alpha}.
\]
Here the corresponding difference is $2(n-4)(1-\alpha)$.
For $a<b=n-1$ and $n=3$ the list is $(1,2,6)$, with
$F(3+\alpha)<F(18/5)=45/52<1$.
The only remaining list, for $n=2$ and $b=1$, is $(1,1,4)$.
Now $F(12/5)=15/14>1$, hence $y<12/5$. Since $b_1=1$, we obtain
$e=3-y>3/5>\alpha$, as needed in~\eqref{eq:couple}.
Lemma~\ref{lem:iz} gives $e_1<1$ for $I$ and $Z$, completing
Theorem~\ref{thm:sharp}.\hfill$\square$

\section*{Disclosure and reproducibility}
OpenAI Codex (GPT-6) was used extensively for searching the literature,
developing the results, writing proofs, preparing the Lean formalization
and Python code, and drafting this manuscript. The Lean checks cover the statements described in
Section~\ref{sec:illustration}. Checking a formal statement does not
certify its correspondence to the prose or establish priority.
No independent human verification is claimed.

\end{document}